\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{graphicx,booktabs,longtable,array,calc}
\usepackage{xcolor,textcomp,url}
\usepackage{upquote}
\usepackage{placeins}

\numberwithin{equation}{section}
\begin{document}
\title[Thermal zeros and density response]{Thermal-zero geometry and density-probe passivity in the Yang--Lee conformal model}
\author*[1]{\fnm{Rongzhen} \sur{Dai}}\email{dairongzhen3@gmail.com}
\affil[1]{\orgname{Independent Researcher},~\orgaddress{\city{Yangzhou},~\country{China}}}
\abstract{Two models can have the same complete thermal trace and the same zero-temperature low-frequency density-response coefficient, yet opposite spectral weights at the same transition frequency. In a four-dimensional projection of a two-site particle coupled to the Yang--Lee conformal model \(M(2,5)\), we construct an isospectral Hermitian comparator with the same density operator and low-frequency coefficient as the primary-coupled model. The ground-state mean density fixes an upper bound on the coefficient for Hermitian comparators with the same gaps and probe. The primary-coupled coefficient exceeds that bound in four dimensions with the uncoupled carrier splitting below the primary gap and sufficiently weak nonzero coupling. More generally, in every fixed admissible finite projection retaining both primary states, the weak-coupling ordinary-trace response at zero temperature has a positive low-frequency coefficient and a negative residue at an isolated real pole under the stated nondegeneracy conditions. We quantify the tolerance to frequency error and broadening in real-spectrum examples. For the complete uncoupled conformal trace, we classify the complex-temperature zeros and derive their boundary accumulation law.}
\maketitle
\noindent ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}

\section{Thermal analytic data and the density-probe question}\label{thermal-analytic-data-and-the-density-probe-question}

Can the thermal trace determine the sign of a density weight at a given transition? Consider a particle hopping between two sites. A weak oscillating bias couples to \(D=(n_1-n_2)/2\), half the difference of the site occupations. In a closed Hermitian system at equilibrium, its positive-frequency spectral weights are nonnegative. We use this sign as the passivity test for the chosen probe. A line weight is the signed strength at a transition frequency. The low-frequency coefficient is defined as minus the zero-frequency limit of the retarded response.

In the four-dimensional block retaining both primaries of the Yang--Lee model \(M(2,5)\), a Hermitian comparator shares the full spectrum, the density operator \(D\) and the zero-temperature low-frequency coefficient of the primary-coupled model, yet the two responses have opposite weights at one and the same transition. Their ordinary traces \(\operatorname{Tr}e^{-\beta H}\) agree for every complex \(\beta\). Fixing the ground-state mean of \(D\) adds a constraint: it fixes the density variance, and at weak coupling with the uncoupled carrier splitting below the primary gap the primary-coupled coefficient exceeds the upper bound allowed by nonnegative weights at the same gaps. The excess rules out Hermitian equilibrium comparators that also match the coefficient and mean density. Section 5.1 gives both results and their hypotheses.

In the coupled model, thermal expectations use the ordinary matrix trace \(\operatorname{Tr}(Oe^{-\beta H})/\operatorname{Tr}(e^{-\beta H})\) for an observable \(O\). For sufficiently weak nonzero coupling in each fixed finite projection specified in Sec.~\ref{weak-coupling-negative-poles-despite-a-positive-low-frequency-coefficient}, the zero-temperature response has a positive low-frequency coefficient and a negative weight at a positive-frequency pole. The real-spectrum examples quantify the frequency resolution needed to distinguish the negative line.

For the complete uncoupled thermal trace, a character sums the energy weights within one family of conformal states. At complex inverse temperature the weights from the two characters can cancel. We locate all such cancellations and compute their accumulation rate, giving a benchmark for character truncations. Potentials of partition-function zeros already appear in nonunitary Yang--Lee field theory \cite{r13}.

Table~\ref{tbl:models} identifies the Hamiltonians and trace prescriptions. The module-selector example in Sec.~4 calibrates the displacement of one thermal zero against the change in a positive low-frequency coefficient by varying a single coupling. This is a calibration within that Hamiltonian.

\begin{table}[htbp]
\centering
\caption{Constructions, trace prescriptions and roles in the Yang--Lee model.}\label{tbl:models}
\fontsize{8.5}{10.5}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.255\linewidth}>{\raggedright\arraybackslash}p{.365\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}@{}}
\toprule
Construction & Space and trace & Role \\
\midrule
Uncoupled complete \(M(2,5)\) thermal trace & Full irreducible characters; fixed inverse-temperature lift & Complete thermal-zero classification and boundary laws \\
Module-selector carrier & Complete conformal characters and full carrier Fock space; ordinary trace at finite real inverse temperature & Positive-response calibration with certified zero-displacement errors \\
Primary zero-mode carrier & Conserved \(Q=1\) carrier block; finite energy projection retaining both primaries; zero-temperature ordinary-trace limit & Negative density-pole residue and finite-resolution diagnostic \\
Isospectral Hermitian comparator & Four-dimensional block; same energies and ordinary thermal trace & Opposite line sign at fixed density operator and low-frequency coefficient \\
\bottomrule
\end{tabular}
\end{table}

The response comparison starts with the observable. The fixed-observable metric issue is established in quasi-Hermitian quantum mechanics \cite{r5,r6,r7}. Sticlet et al.~use normalized \(H/H^{\dagger}\) evolution \cite{r8}, and Tetling et al.~distinguish the physical observable from its metric-transformed operator \cite{r9}. Xian et al.~use an ordinary-trace Kubo prescription and obtain negative zero-frequency weight in non-Hermitian holography and a rotor model \cite{r11}. Their momentum-dependent rotor response also contains finite-frequency poles, and the rotor model includes a stable branch with negative zero-frequency weight. The rotor comparison concerns the current response. We calculate the sign of a specified finite-frequency density-pole residue and of the low-frequency coefficient in a single response of a carrier with a fixed density operator \(D\). Schomerus derives passive-scattering constraints \cite{r10}, and Liu et al.~extract a signed \(M(2,5)\) boundary-projection ratio (\emph{Extracting Boundary Conformal Data from Periodic Non-Hermitian Critical Chains}, \href{https://arxiv.org/abs/2606.16785v2}{arXiv:2606.16785v2}, 2026). Our line weight is a dynamical transition product in a specified probe coupling.

For the thermal calculation, Duke supplies the classical special values, a degree-one modular coordinate (Hauptmodul), and a nonzero derivative identity \cite{r4}. These identities give the starting zeros in a classical modular coordinate. Section 3 converts them to a complete congruence enumeration, establishes the boundary count and evaluates the finite offset in the angular mean of the logarithmic potential. Mussardo, Bonsignori and Trombettoni study fugacity zeros of the massive integrable Yang--Lee theory using the thermodynamic Bethe ansatz \cite{r13}, whereas our variable is the lifted inverse temperature of its conformal thermal trace. Liu et al.~derive the full finite-length transverse-field Ising partition function at complex inverse temperature and analyze its Fisher-zero lines in the thermodynamic limit \cite{r14}. Here the spatial circumference is fixed, the trace includes the full characters, and the boundary limit describes the accumulation of its complex-temperature zeros. Equations and finite counts are expressed in \(x=e^{-\beta/5}\), where \(\beta\) is complex inverse temperature on the specified lift with \(\operatorname{Re}\beta>0\).

Sections 2 and 3 define the trace and obtain the thermal geometry. Section 4 defines the response and gives the module-selector calibration. Section 5 derives the negative-pole result, constructs the isospectral comparison and gives the moment bound. Section 6 discusses realization and changes to the coupling.

\section{Complete-character thermal trace and logarithmic potential}\label{complete-character-thermal-trace-and-logarithmic-potential}

The spinless modular bootstrap uses a logarithmic potential of zeros to organize boundary estimates for unitary compact theories at large central charge (Claude, \emph{The spinless modular bootstrap at large central charge}, \href{https://hexagonmath.org/2611.00174v1}{Hexagon preprint 2611.00174v1}, 2026). We use the potential representation for the complete nonunitary trace defined below and derive its boundary estimates from the exact zero set.

\subsection{Complete characters and thermal continuation}\label{complete-characters-and-thermal-continuation}

The diagonal \(M(2,5)\) theory has \(c=-22/5\) and highest weights \(h_{\phi }=-1/5\) and \(h_{1}=0\). Its irreducible characters can be expressed through Rogers--Ramanujan products \cite{r2,r3}:

\begin{equation}\label{eq:display-001}
G(q)=\prod_{n\equiv1,4\ (\mathrm{mod}\ 5)}(1-q^n)^{-1},\qquad
H(q)=\prod_{n\equiv2,3\ (\mathrm{mod}\ 5)}(1-q^n)^{-1},
\end{equation} \begin{equation}\label{eq:display-002}
\chi_\phi(q)=q^{-1/60}G(q),\qquad
\chi_1(q)=q^{11/60}H(q).
\end{equation}

For real \(\beta >0\) and zero angular potential, with the circle energy scale absorbed in \(\beta \),

\begin{equation}\label{eq:display-003}
Z_M(\beta)=\chi_\phi(e^{-\beta})^2+\chi_1(e^{-\beta})^2
=e^{\beta/30}F(e^{-\beta/5}),
\end{equation} \begin{equation}\label{eq:display-004}
\boxed{F(x)=G(x^5)^2+x^2H(x^5)^2,\qquad |x|<1.}
\end{equation}

We continue this real-temperature trace holomorphically to \(\operatorname{Re}\beta >0\). Fractional powers are fixed by the \(\beta \) lift; they are not independently reset to principal powers of q. The physical expression \(|\chi _{\phi }(\tau )|^{2}+|\chi _{1}(\tau )|^{2}\) for unrestricted complex \(\tau \) is not itself a holomorphic function of \(\tau \).

\(F(0)=1\) and the nonnegative integer Taylor coefficients of \(F\) count states in the ordinary character trace. Thermal growth is governed by \(c_{\rm eff}=2/5\), whereas the Virasoro algebra and null-state structure retain \(c=-22/5\).

\subsection{Potential, boundary estimates and the actual limiting procedure}\label{potential-boundary-estimates-and-the-actual-limiting-procedure}

Set \(u(x)=\log |F(x)|\). Its distributional Laplacian is

\begin{equation}\label{eq:display-005}
\boxed{\Delta u=2\pi\sum_{F(a)=0}m_a\delta_a.}
\end{equation}

The measure is positive because zero multiplicities \(m_a\) are positive integers. This statement survives nonunitarity. Its ``charges'' live in the complex-temperature variable and are mathematical counting sources.

Let \(G_N\) and \(H_N\) retain chiral levels through N and define \(F_N=G_N(x^{5})^{2}+x^{2}H_N(x^{5})^{2}\). On \(|x|\le r<R<1\), positivity and the first omitted level give

\begin{equation}\label{eq:display-006}
\boxed{\|F-F_N\|_r
\le (r/R)^{5(N+1)}[F(R)-F_N(R)]
\le (r/R)^{5(N+1)}F(R).}
\end{equation}

Thus \(F_N\to F\) uniformly on compact subdisks. The logarithmic potentials converge locally in \(L^{1}\), and their Riesz measures converge distributionally. On compact subsets avoiding zeros, the logarithms converge uniformly. N is a character cutoff, not a volume or a central charge. Dividing by the growing polynomial degree would suppress the fixed interior zero masses.

Boundary control comes from the model itself. With \(s=R^{5}\) and products retaining exactly the factors whose exponents n satisfy \(n\le M\), the omitted logarithmic product is bounded by

\begin{equation}\label{eq:display-007}
B_M(s)=\frac{s^{M+1}}{(1-s)(1-s^{M+1})}.
\end{equation}

For \(B_M<1\),

\begin{equation}\label{eq:display-008}
F(R)\le
\frac{G_{\le M}(s)^2+R^2H_{\le M}(s)^2}{[1-B_M(s)]^2}.
\end{equation}

At rational R the right side is rational. It gives a constant harmonic majorant for u in the disk, and Jensen gives

\begin{equation}\label{eq:display-009}
n(\rho)\log(R/\rho)\le\log F(R),\qquad0<\rho<R<1.
\end{equation}

The complete irreducible characters are essential. Reduced \(M(2,5)\) characters contain additional null-state factors; a nonvacuum sector is not a single positive exponential after removing descendants. Consequently the unitary bootstrap kernel, its positive Cardy mass and its optimal large-c slope are not obtained by substituting either c or \(c_{eff}\) in the Hexagon preprint cited above.

\section{Complete thermal-zero geometry and boundary accumulation}\label{complete-thermal-zero-geometry-and-boundary-accumulation}

The full divisor follows from the classical Rogers--Ramanujan coordinate and an injective primitive-lattice parametrization. Appendix C proves completeness and the error terms. Appendix E retains finite tail and contour certificates as arithmetic controls.

\subsection{The full divisor and its boundary accumulation}\label{the-full-divisor-and-its-boundary-accumulation}

Let \(\rho (m)\) denote the number of solutions of \(j^{2}\equiv -1\) modulo m. The complete set of disk-interior zeros is

\begin{equation}\label{eq:thermal-divisor}
\boxed{x_{N,j}=\exp\!\left[-\frac{2\pi}{25N}+\frac{2\pi i j}{25N}\right],
\quad N\ge1,\quad 0\le j<25N,\quad j^2\equiv-1\pmod{25N}.}
\end{equation}

There are no duplicates in this enumeration, and every root is simple. With \(\omega _{1}(N)\) the number of distinct prime factors \(p\equiv 1\) mod4,

\begin{equation}\label{eq:display-011}
\rho(25N)=
\begin{cases}
2^{1+\omega_1(N)-\mathbf1_{5\mid N}},&
N=2^\epsilon\prod_{p\equiv1\ (4)}p^{e_p},\quad\epsilon\in\{0,1\},\\
0,&\text{otherwise}.
\end{cases}
\end{equation}

Set \(K_{0}=2\pi /25\), \(h=\log (1/r)\) and \(Y=K_{0}/h\). The open- and closed-disk counts are exactly

\begin{equation}\label{eq:display-012}
n_{<}(r)=\sum_{N<Y}\rho(25N),\qquad
n_{\le}(r)=\sum_{N\le Y}\rho(25N).
\end{equation}

The sharp centered open zero-free disk is \(|x|<\exp(-2\pi/25)\). Its boundary contains \(x_*=\exp[(-2+14i)\pi/25]\) and its conjugate. The next modulus is \(\exp(-\pi/25)\). The exact count \(n(0.78)=2\) sharpens the independent Jensen bound \(n(0.78)\le16\) in Appendix E.1. The closed disks at radii \(0.9,0.96,0.99\) contain \(4,6,18\) zeros, respectively. Exact rational bounds distinguish each radius from the adjacent root shells.

Primitive-lattice counting gives

\begin{equation}\label{eq:display-013}
\sum_{N\le X}\rho(25N)=\frac5{2\pi}X+O(\sqrt X\log(2X)),
\end{equation} \begin{equation}\label{eq:radial-count}
\boxed{n(r)=\frac1{5h}+O\!\left(h^{-1/2}\log(1/h)\right),\qquad h\downarrow0.}
\end{equation}

Thus the positive Riesz measure is explicitly known, including its boundary accumulation rate. Its angular logarithmic-potential mean satisfies the exact finite sum

\begin{equation}\label{eq:display-015}
J(r):=\frac1{2\pi}\int_0^{2\pi}\log|F(re^{i\theta})|\,d\theta
=\sum_{N<Y}\rho(25N)(K_0/N-h),
\end{equation} \begin{equation}\label{eq:jensen-law}
\boxed{J(r)=\frac15\log(1/h)+C_F+
O\!\left(\sqrt h\log(1/h)\right).}
\end{equation}

The constant is explicit:

\begin{equation}\label{eq:display-017}
\boxed{C_F=\frac15\left[\log\frac{2\pi}{25}+\gamma_E-1+\frac{\log5}{6}
+\frac{L'(1,\chi_4)}{L(1,\chi_4)}-2\frac{\zeta'(2)}{\zeta(2)}\right]
\simeq-0.030002374104.}
\end{equation}

Here \(\chi _{4}\) is the nontrivial Dirichlet character modulo four, \(\gamma _E\) is Euler's constant and \(\zeta \) is the Riemann zeta function. Appendix C derives the expression from the Laurent constant of the shell Dirichlet series and bounds the remaining tail. This is an angular mean in the complex-temperature disk, distinct from real-temperature Cardy growth. The coefficient 1/5 follows from the two congruence-lattice densities. The roots accumulate at the boundary; the infimum of pairwise distances over the entire root set is zero.

Appendix C proves completeness using the two \(\Gamma(5)\) orbits where the character ratio \(r(\tau)\) equals \(i\) or \(-i\), an injective integer parametrization, Gaussian factorization and the Chinese remainder theorem. The M\"{o}bius lattice argument supplies the asymptotic error term; exact finite enumeration provides a reproducible arithmetic check. The same package also certifies the nearest neighbour of \(x_*\) as \(x_{25,182}\), at distance about 0.2210270064, separately from the radial first-to-second-shell gap about 0.1041436991. Fig.~\ref{fig:thermalzeros} shows the zero locations and the finite-shell counting samples.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{Fig1.pdf}
\caption{Complete-character thermal zeros from the saved arithmetic certificate for \(1\le N\le250\): 200 points. (a) Complex-plane locations; the nearest conjugate pair lies on the dashed circle \(|x|=\exp(-2\pi/25)\), bounding the zero-free open disk. (b) Integer-shell samples \(A(X)/X\), joined by lines, with \(A(X)=\sum_{N\le X}\rho(25N)\), compared with the proven coefficient \(5/(2\pi)\). Only the finite shell range is drawn; the complete classification and error term follow from Appendix C.}\label{fig:thermalzeros}
\end{figure}

\FloatBarrier
\section{Certified thermal-zero/response calibration in a module-selector model}\label{a-specified-carrier-connects-thermal-zeros-to-a-current-response}

For a perturbation \(v_sD\), use the ordinary-trace retarded response at real inverse temperature \(\beta\), with \(\hbar=1\):
\[
\chi_{DD}^R(u)=-i\theta(u)\operatorname{Tr}\!\bigl(\rho_\beta[D(u),D]\bigr),
\quad D(u)=e^{iHu}De^{-iHu},\quad
\rho_\beta=\frac{e^{-\beta H}}{\operatorname{Tr}e^{-\beta H}}.
\]
We write \(\chi_{DD}^R(z)\) for its Fourier--Laplace transform with kernel \(e^{izu}\), continued meromorphically where needed as in Appendix D.3. The low-frequency coefficient is \(C^{\mathrm{AC}}=-\chi_{DD}^R(0)\) when regular at zero. For a finite diagonalizable Hamiltonian with a real spectrum and a unique gapped ground state, the zero-temperature formula is
\[
C^{\mathrm{AC}}_{T=0}=2\sum_{j>0}\frac{w_j}{\Omega_j},\qquad
w_j=\langle l_0|D|r_j\rangle\langle l_j|D|r_0\rangle,\qquad
\Omega_j=\mathcal E_j-\mathcal E_0>0,
\]
where the left and right eigenvectors obey \(\langle l_i|r_j\rangle=\delta_{ij}\). A positive weighted sum is consistent with an individual negative weight.

This example uses a two-site carrier whose hopping depends on the conformal module. Let \(P_\phi,P_1\) project onto the complete diagonal modules and set \(t_\phi=t+g\), \(t_1=t\). For \(s=\phi,1\) define
\[
 h_s=dD-t_s(c_1^\dagger c_2+c_2^\dagger c_1),\qquad
 H_{\mathrm{tot}}=H_M\otimes I+\sum_s P_s\otimes h_s .
\]
Here \(c_i\) annihilates a fermion on site \(i\), \(D=(n_1-n_2)/2\), and \(Q=n_1+n_2\) is conserved. The module projectors commute with \(H_M\). Appendix B.4 gives the source-dependent form of \(h_s\) and the response convention.

At zero chemical potential the carrier trace is \(Z_c(\beta,t_s)=2+2\cosh(\beta E_s)\) with \(E_s^2=t_s^2+d^2/4\). Write \(A_s(\beta)=\chi_s(e^{-\beta})^2\). The coupled thermal function is
\[
 Z_{\mathrm{tot}}(\beta,g)=A_\phi(\beta)Z_c(\beta,t+g)+A_1(\beta)Z_c(\beta,t).
\]
At real \(\beta>0\), the retarded low-frequency coefficient \(C^{\mathrm{AC}}\) is a weighted average of the nonnegative carrier coefficients. Its weights are the normalized products \(A_sZ_c\). With \(g=0\), the thermal function factorizes as \(Z_M(\beta)Z_c(\beta,t)\), where \(Z_M=A_\phi+A_1\). For \(\operatorname{Re}\beta>0\), \(Z_c\) is nonzero. The simple zero \(\beta_*=(2-14i)\pi/5\) of \(Z_M\), corresponding to \(x_*\) on the specified lift, therefore continues as \(\beta_{\mathrm{zero}}(g)\). Its slope at zero coupling is
\[
 k=-\frac{A_\phi(\beta_*)\partial_t Z_c(\beta_*,t)}
          {Z_c(\beta_*,t)Z_M'(\beta_*)}.
\]

For \(t=1/2\), \(d=1\), response inverse temperature \(\beta_0=2\), and real \(|g|\le0.001\), set \(\Delta\beta=\beta_{\mathrm{zero}}(g)-\beta_*\) and \(\widehat g=\operatorname{Re}(\overline{k}\Delta\beta)/|k|^2\). Write \(C_0=C^{\mathrm{AC}}(0)\) and \(c_1=\partial_g C^{\mathrm{AC}}|_0\) at \(\beta_0\). Appendix B certifies
\[
 |\Delta\beta-kg|\le27g^2,\qquad
 |C^{\mathrm{AC}}(g)-C_0-c_1g|\le0.3g^2,\qquad
 |C^{\mathrm{AC}}(g)-C_0-c_1\widehat g|\le1.785g^2.
\]
This provides a single-parameter calibration of the positive response coefficient from the zero displacement. At \(g=0.001\), its estimate and the independently evaluated response differ by about \(5.27\times10^{-8}\), within the \(1.785\times10^{-6}\) bound. Appendix B.4 gives the numerical values and the effect of an error in tracking the zero.

\section{Primary-field coupling and density response}\label{primary-field-coupling-and-density-response}

A global module selector and the bulk primary \(\phi \) have different matrix content. Here \(\phi \) has \(h_{\phi }=\bar h_{\phi }=-1/5\) and total dimension \(-2/5\). The operator \(V\) is the spatial zero mode of the field, averaged over a circle of length \(2\pi\) and projected to finite chiral levels. The bath Hamiltonian \(H_Y\) is measured relative to the \(\phi\) ground-state energy. This is a global zero-mode coupling; Appendix G separately defines a local continuum candidate. The finite calculation uses the indefinite Gram form and the \(M(2,5)\) bulk structure constant \(C_{\phi \phi }^{\phi }\simeq -1.9113126999\) \cite{r3}. In the two-highest-weight projection,

\begin{equation}\label{eq:display-032}
H_{Y,0}=\operatorname{diag}(2/5,0),\quad
\eta_0=\operatorname{diag}(-1,1),\quad
V_0=\begin{pmatrix}0&-1\\1&C_{\phi\phi}^{\phi}\end{pmatrix}.
\end{equation}

In the two-primary projection and the level-one projection described in Appendix A, restrict the two-site carrier to the conserved \(Q=1\) block and define

\begin{equation}\label{eq:primary-hamiltonian}
H(0,v_s)=H_Y\otimes I+I\otimes
\left[-t\sigma_x+\frac{d+v_s}{2}\sigma_z\right]
+gV\otimes\sigma_z,\qquad D=I\otimes\frac{\sigma_z}{2},
\end{equation} \begin{equation}\label{eq:display-034}
H(a,v_s)=e^{iaD}H(0,v_s)e^{-iaD}.
\end{equation}

The scalar source difference \(v_s\) is distinct from the boson velocity v below. The coupling is \(gV(n_{1}-n_{2})=2g(V\otimes I)D\). Use the ordinary trace \(Z=\operatorname{Tr}\exp(-\beta H)\), \(F_{\mathrm{therm}}=-\beta^{-1}\log Z\) and \(C^{\mathrm{iso}}=-\partial ^{2}F_{\rm therm}/\partial v_s^{2}\) at \(a=v_s=0\). The static curvature with respect to the bond phase is zero. Appendix A specifies the level-one matrices and the ten-dimensional tensor product.

At zero temperature for a finite diagonalizable model with a real spectrum and a unique gapped ground state, the isolated ground-state branch \(\mathcal E_0(v_s)\) of \(H(0,v_s)=H(0,0)+v_sD\) gives \(C^{\mathrm{iso}}_{T=0}=C^{\mathrm{AC}}_{T=0}=-\mathcal E_0''(0)\). Second-order eigenvalue perturbation gives \(\mathcal E_0''(0)=-2\sum_{j>0}w_j/\Omega_j\). The following example at \(\beta=5\) illustrates the difference between the two coefficients at finite temperature.

At \(t=0.2,d=0.4,g=0.06,\beta =5\), the four-dimensional calculation gives \(C^{\mathrm{AC}}\simeq -0.3054464038\) while \(C^{\mathrm{iso}}\simeq +0.8107559012\). Including level-one descendants gives a ten-dimensional check with \(C^{\mathrm{AC}}\simeq -0.3409970475\). At these parameters both calculations conserve charge, have real spectra, and satisfy the identity \(K_{aa}^R(z)=z^2\chi_{DD}^R(z)\) derived in Appendix B.4. Let \(B_{ij}=\langle l_i|D|r_j\rangle\) for paired left and right eigenvectors normalized by \(\langle l_i|r_j\rangle=\delta_{ij}\). The ordinary-trace spectral product \(B_{ij}B_{ji}\) can differ from \(|B_{ij}|^2\).

For \(t\ne0\) and \(g\ne0\), no positive inner product makes both \(H\) and the fixed density \(D\) self-adjoint. If a positive \(\Omega \) made both H and the specified D self-adjoint, distinct position eigenvalues of D would make \(\Omega \) block diagonal, diag(A,B). Nonzero hopping forces \(A=B\). The two position blocks then require \([H_Y,A]=0\) and \(V^{\dagger}A=AV\). In the two nondegenerate highest-weight states, \(A=\operatorname{diag} (a,b)\) with a,b\textgreater0, while the opposite signs of the off-diagonal V entries require \(b=-a\). This is a contradiction. This proof holds for every finite energy projection containing the two primaries: the vacuum and \(\phi \) ground states remain nondegenerate eigenstates of \(H_Y\), so their rows of a positive A cannot mix with added descendants. No simplicity assumption on higher energies is required. It establishes a cutoff-wise obstruction without taking a continuum limit.

The four- and ten-dimensional calculations illustrate the finite-projection result.

\subsection{Negative density-pole residues with a positive low-frequency coefficient}\label{weak-coupling-negative-poles-despite-a-positive-low-frequency-coefficient}

Write \(\Delta=2/5\) and \(E=\sqrt{t^2+d^2/4}\). Fix a finite-rank projection \(P\), independent of \(g\), on the irreducible, null-state-quotiented conformal space, with \(P^2=P\), \([P,H_Y]=0\) and \(P^\dagger\eta=\eta P\). Its range contains both primary states. Write \(\eta_P\) for the restriction of the nondegenerate conformal Gram form to \(\operatorname{Ran}P\); this restriction is nondegenerate. The compressed operators are \(H_{Y,P}=H_Y|_{\operatorname{Ran}P}\) and \(V_P=PVP|_{\operatorname{Ran}P}\), denoted \(H_Y,V\) in the Hamiltonian above. All remaining retained energies are at least one. Take real \(t\ne0,d,g\). At \(g=0\) the ground state is \((\phi,-)\), and \((1,-)\) is an isolated real eigenstate unless \(2E=\Delta\).

\textbf{Weak-coupling result.} For every such projection and every \(2E\ne \Delta \) there exists a positive, projection-dependent \(g_P\) such that, for real \(0<|g|<g_P\), the zero-temperature ordinary-trace density response has an isolated real positive-frequency pole near \(\Delta \) with residue

\begin{equation}\label{eq:negative-pole}
\boxed{w_1(g)=-A_1g^2+O_P(g^3),\qquad
A_1=\frac{4t^4}{E^2(\Delta^2-4E^2)^2}>0.}
\end{equation}

Here \(w_{1}=B_{01}B_{10}\) is invariant under eigenvector rescaling. It is the signed weight multiplying \(\delta (\omega -\Omega _{1})\) in \(-\operatorname{Im}\chi _{DD}(\omega +i0)/\pi \) when the real-frequency response is defined. In the general finite matrix it equivalently specifies the local meromorphic resolvent pole. The frequency is

\begin{equation}\label{eq:display-036}
\Omega_1(g)=\Delta+C\frac d{2E}g+O_P(g^2),\qquad C=C_{\phi\phi}^{\phi}.
\end{equation}

Meanwhile the zero-temperature low-frequency coefficient is continuous at \(g=0\) and obeys

\begin{equation}\label{eq:display-037}
C^{\rm AC}_P(0)=\frac{t^2}{4E^3}>0.
\end{equation}

The coefficient therefore stays positive for sufficiently weak coupling while the isolated real-frequency pole has negative residue. The leading residue depends on the lowest primary transition \(V_{1\phi}V_{\phi 1}=-1\) and the carrier parameters. The spectral projections of the isolated ground and vacuum branches control the local conclusion even when higher energies are degenerate or complex.

For \(d\ne 0\) and the low-band condition \(0<2E<\Delta \), the second branch \((\phi ,-)\to (1,+)\) is also isolated from descendants and has

\begin{equation}\label{eq:display-038}
\Omega_2(g)=\Delta+2E+C\frac d{2E}g+O_P(g^2),
\end{equation} \begin{equation}\label{eq:display-039}
w_2(g)=-A_2g^2+O_P(g^3),\qquad
A_2=\frac{d^2t^2}{E^2\Delta^2(\Delta+2E)^2}.
\end{equation}

The separation tends to \(2E\). The limiting residue ratio depends only on \(t,d,\Delta\):

\begin{equation}\label{eq:display-040}
\boxed{\lim_{g\to0}\frac{w_2(g)}{w_1(g)}=
\frac{d^2(\Delta-2E)^2}{4t^2\Delta^2}.}
\end{equation}

Table~\ref{tbl:t1} reports the finite-temperature low-frequency coefficient \(C^{\mathrm{AC}}\) and the summed signed spectral weight for \(t=0.1,d=0.2,g=0.001\) and \(\beta=5\).

\begin{table}[htbp]
\centering
\caption{Finite-temperature response at \(t=0.1,d=0.2,g=0.001,\beta=5\). The signed residue is summed over \(0.35<\omega<0.45\).}\label{tbl:t1}
\fontsize{8.5}{10.5}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.42\linewidth}>{\raggedleft\arraybackslash}p{.15\linewidth}>{\raggedleft\arraybackslash}p{.35\linewidth}@{}}
\toprule
Projection & \(C^{\mathrm{AC}}\) & Signed residue summed over \(0.35<\omega <0.45\) \\
\midrule
Two primaries, dimension 4 & 0.54853127 & \(-2.3653906\times 10^{-6}\) \\
Level-one descendants, dimension 10 & 0.54846413 & \(-2.3374691\times 10^{-6}\) \\
\bottomrule
\end{tabular}
\end{table}

In these 4D and 10D real-spectrum examples, the zero-temperature values of \(C^{\mathrm{AC}}\) are about 0.90959498 and 0.90959497, and the isolated near-\(\Delta\) line has weight about \(-3.1176\times10^{-6}\) in both. Table~\ref{tbl:t1} gives the signed sums in \(0.35<\omega<0.45\) at \(\beta=5\). At positive temperature, excited-state transitions can contribute at common frequencies, so the full signed sum determines the weight at a frequency.

For a positive Hilbert space, a Gibbs state or its ground-state limit and a Hermitian density, the positive-frequency Kubo measure is nonnegative: it contains \((p_i-p_j)|D_{ij}|^{2}\) for \(E_j>E_i\). Consequently no closed equilibrium Hermitian system, even with additional auxiliary degrees of freedom, can reproduce the pole with negative residue in this scalar response. Applying equilibrium spectral positivity to these explicit residues yields a model-specific obstruction to a positive equilibrium Hermitian realization. Its model-specific content is the unavoidable weak-coupling pole, the explicit coefficient and ratio, and their preservation under every stated finite energy projection. An open or postselected realization changes the averaging rule and must recompute the response \cite{r8,r9,r11}.

Appendix D gives the perturbation and indefinite-pairing proofs. The coupling window \(g_P\) and higher-order errors are projection-dependent; uniform cutoff control is required to pass to the full conformal space.

\subsubsection{Matching the thermal trace and the low-frequency coefficient}\label{sec:isospectral-matching}

In the two-primary \(Q=1\) block the four uncoupled energies are \(-E,E,\Delta-E,\Delta+E\). They are distinct for \(t\ne0\) and \(2E\ne\Delta\) and remain real and simple for sufficiently small real \(g\) by Appendix D.1. Write \(\mathcal E_0\) for the ground energy, \(\mathcal E_\star\) for the energy at the negative-weight gap \(\Omega_1(g)\), and \(\mathcal E_a,\mathcal E_b\) for the other two energies.

Take orthonormal site vectors \(|L\rangle,|R\rangle\) in one bath module with density eigenvalues \(+1/2,-1/2\). Define
\[
|u_0\rangle=\cos\vartheta\,|L\rangle+\sin\vartheta\,|R\rangle,\qquad
|u_\star\rangle=-\sin\vartheta\,|L\rangle+\cos\vartheta\,|R\rangle .
\]
Complete the basis with the site vectors \(|u_a\rangle,|u_b\rangle\) in the other module and set
\[
H_{\mathrm{iso}}=\sum_{j\in\{0,\star,a,b\}}\mathcal E_j\,|u_j\rangle\langle u_j|.
\]
Thus \(\operatorname{Tr}e^{-\beta H_{\mathrm{iso}}}=\operatorname{Tr}e^{-\beta H}\) for every complex \(\beta\). Its only zero-temperature positive-frequency line with nonzero density weight has \(w_H=\tfrac14\sin^2(2\vartheta)\) at \(\Omega_1(g)\). Whenever the primary-coupled response satisfies
\[
0<\frac{C^{\mathrm{AC}}_{T=0}\Omega_1(g)}2\le\frac14,
\]
choose \(\vartheta\) so that \(w_H=C^{\mathrm{AC}}_{T=0}\Omega_1(g)/2\). The comparator has the same \(C^{\mathrm{AC}}_{T=0}\) and the same \(D\), with \(w_H>0\) and \(w_1(g)<0\) at the selected gap.

For \(t=0.1,d=0.2,g=0.001\), both low-frequency coefficients are approximately \(0.909594984332\). The selected gap is \(\Omega_1\simeq0.398647532565\). The weights are \(w_1\simeq-3.11762528\times10^{-6}\) and \(w_H\simeq0.181303898069\). Holding \(t,d\) at these values, the matching weight tends to \(t^2\Delta/(8E^3)\simeq0.1767766953\) as \(g\to0\). Its strict separation from \(0\) and \(1/4\) ensures that the construction holds for all sufficiently small nonzero real \(g\).

\subsubsection{A bound from the ground-state mean density}\label{sec:density-moment-bound}

The ground-state mean \(m=\langle l_0|D|r_0\rangle\) is real for the primary-coupled examples. In the conserved one-particle block, \(D^2=I/4\), and completeness gives
\[
v_D=\tfrac14-m^2=\sum_{j>0}w_j .
\]
For a Hermitian comparator with the same spectrum, \(D\) and \(m\), every \(w_j\) is nonnegative. If \(\Omega_{\min}\) and \(\Omega_{\max}\) are the smallest and largest gaps from the ground in the full spectrum, including gaps with zero density weight, then
\[
\frac{2v_D}{\Omega_{\max}}\le C^{\mathrm{AC}}_{T=0}
\le\frac{2v_D}{\Omega_{\min}}.
\]
In the four-dimensional low band \(0<2E<\Delta\) with \(t\ne0\) and sufficiently small nonzero real \(g\), the three gaps obey \(\Omega_c<\Omega_1<\Omega_2\) by continuity, where \(\Omega_c\to2E\) is the gap to the other \(\phi\) branch. The two vacuum branches retain negative Gram signs, with a positive Gram sign for the ground. Since \(D\) is self-adjoint for the product Gram form, the signed products at these two gaps satisfy \(w_1<0\) and \(w_2\le0\) by Appendix D.2. It follows that
\[
\begin{aligned}
C^{\mathrm{AC}}_{T=0}-\frac{2v_D}{\Omega_c}
={}& 2w_1\left(\frac{1}{\Omega_1}-\frac{1}{\Omega_c}\right)\\
&+2w_2\left(\frac{1}{\Omega_2}-\frac{1}{\Omega_c}\right)>0 .
\end{aligned}
\]
The violation excludes a Hermitian comparator that simultaneously matches the spectrum, \(D\), \(m\) and \(C^{\mathrm{AC}}_{T=0}\). For the parameters above, \(m\simeq-0.350123863037\) and the four-dimensional upper bound is \(0.909587248366\). The excess is \(7.73596600\times10^{-6}\). The comparator in the preceding construction has \(m_H\simeq-0.262099412306\) when the matching solution is chosen in \(\pi/4\le\vartheta\le\pi/2\). At the same parameter point the level-one ten-dimensional calculation gives an upper-bound excess of \(7.73541378\times10^{-6}\). This last value is a numerical check at the specified point.

\subsection{Finite resolution and frequency tracking}\label{finite-resolution-and-frequency-tracking}

For fixed P, \(t\ne 0\) and \(2E\ne \Delta \) under the conditions of \S 5.1, define

\begin{equation}\label{eq:display-041}
S_\eta(\omega,g)=-\frac1\pi\operatorname{Im}\chi_{DD}(\omega+i\eta,g),\qquad\eta>0.
\end{equation}

The zero-temperature ordinary-trace limit is taken first, at fixed P and g. For the stable real-spectrum examples below this is signed Cauchy broadening of real-frequency lines. Under the broader hypotheses permitting complex high eigenvalues, it is the stated local meromorphic-response evaluation. Near the isolated pole,

\begin{equation}\label{eq:display-042}
\chi_{DD}(z,g)=\frac{w_1(g)}{z-\Omega_1(g)}+R_P(z,g),
\end{equation}

where \(R_P\) is jointly analytic near \((\Delta ,0)\), even if higher sectors are defective. At \(g=0\) its derivative is

\begin{equation}\label{eq:display-043}
-\partial_zR_P(\Delta,0)=B_0
=\frac{2\Delta t^2}{E(\Delta^2-4E^2)^2}>0.
\end{equation}

Tracking the actual line center and setting \(\eta =s|g|\), for fixed \(s>0\), gives

\begin{equation}\label{eq:display-044}
\boxed{\frac{S_{s|g|}(\Omega_1(g),g)}{|g|}
=\frac1\pi\left(-\frac{A_1}{s}+sB_0\right)+O_{P,s}(|g|).}
\end{equation}

The implicit-function theorem gives a unique nearby broadening at which the response at the tracked line center changes from negative to positive,

\begin{equation}\label{eq:resolution-threshold}
\boxed{\eta_{\rm crit}(g)=s_0|g|+O_P(g^2),\qquad
s_0=\sqrt{A_1/B_0}=|t|\sqrt{\frac2{\Delta E}}.}
\end{equation}

This is a local result for \(\eta /|g|\) near \(s_{0}\); its coupling window and higher-order constants may depend on P. At larger broadening, the response at the line center can become positive despite the negative pole residue. If the frequency error is \(\delta (g)=\kappa |g|+O(g^{2})\), with fixed real \(\kappa \), the corresponding expression is

\begin{equation}\label{eq:display-046}
\boxed{\frac{S_{s|g|}(\Omega_1(g)+\delta(g),g)}{|g|}
=\frac{s}{\pi}\left[B_0-\frac{A_1}{\kappa^2+s^2}\right]+O_{P,\kappa,s}(|g|).}
\end{equation}

The leading negative region is \(\kappa ^{2}+s^{2}<s_{0}^{2}\), \(s>0\). For \(|\kappa |<s_{0}\) the local crossing is at \(\eta =\sqrt{s_{0}^{2}-\kappa ^{2}}|g|+O_P(g^{2})\). These formulas hold at fixed positive s and away from the boundary when inferring a sign; the regimes \(s\to 0\) and \(|\kappa |=s_{0}\) require separate analysis. Appendix D supplies the regular-background estimate and local uniqueness proof.

At \(t=0.1,d=0.2,\Delta =0.4\), the leading slope is \(s_{0}=0.5946035575\ldots{}\). Table~\ref{tbl:t2} reports the actual 80-digit results at \(g=0.001\).

\begin{table}[htbp]
\centering
\caption{Tracked density-pole frequency and finite-resolution sign crossing at \(t=0.1,d=0.2,\Delta=0.4,g=0.001\).}\label{tbl:t2}
\fontsize{8.5}{10.5}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.18\linewidth}>{\raggedleft\arraybackslash}p{.188\linewidth}>{\raggedleft\arraybackslash}p{.188\linewidth}>{\raggedleft\arraybackslash}p{.188\linewidth}>{\raggedleft\arraybackslash}p{.188\linewidth}@{}}
\toprule
Projection & Pole \(\Omega _{1}\) & \(\eta _{crit}\) & S at \(\eta =10^{-4}\) & S at \(\eta =10^{-3}\) \\
\midrule
Two primaries, 4D & 0.3986475325652 & 0.0005952650279 & \(-0.009643640964\) & +0.001808110665 \\
Level-one, 10D & 0.3986476425099 & 0.0005952619591 & \(-0.009643519682\) & +0.001808117341 \\
\bottomrule
\end{tabular}
\end{table}

A matched Hermitian-coupling control uses the same projection, carrier, \(Q=1\) block, zero-temperature prescription and parameters. Its real symmetric matrix \(V_H\) is formed by reflecting the upper-triangular entries of \(V\) across the diagonal. In the two-primary projection, \(V_H=\left(\begin{smallmatrix}0&-1\\-1&C\end{smallmatrix}\right)\); the same construction is used for the level-one matrix in Appendix A. Table~\ref{tbl:matched} evaluates each model at its own tracked near-\(\Delta\) line center. With narrow broadening, the response at the tracked line center is negative for the primary coupling and positive for the matched Hermitian control. With broader resolution, both responses at their respective line centers are positive.

\begin{table}[htbp]
\centering
\caption{Matched coupling controls at \(t=0.1,d=0.2,\Delta=0.4,g=0.001\), in the zero-temperature \(Q=1\) response. Each row is evaluated at its own tracked near-\(\Delta\) line center. Source: Online Resource 1, \texttt{original/linewidth/linewidth\_results\_80d.json} (mpmath, 80-digit working precision). Values are rounded to nine decimal places.}\label{tbl:matched}
\fontsize{8.5}{10.5}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.42\linewidth}>{\raggedleft\arraybackslash}p{.25\linewidth}>{\raggedleft\arraybackslash}p{.25\linewidth}@{}}
\toprule
Projection and coupling & \(S_{\eta=10^{-4}}\) & \(S_{\eta=10^{-3}}\) \\
\midrule
4D, primary zero mode & \(-0.009643641\) & \(+0.001808111\) \\
4D, Hermitian control & \(+0.010199975\) & \(+0.003791208\) \\
10D, primary zero mode & \(-0.009643520\) & \(+0.001808117\) \\
10D, Hermitian control & \(+0.010199887\) & \(+0.003791202\) \\
\bottomrule
\end{tabular}
\end{table}

Both signs \(g=\pm 10^{-3}\), \(\pm 10^{-4}\), \(\pm 10^{-5}\) and \(\pm 10^{-6}\) approach the same scaled threshold. Spectral evaluation and direct matrix-resolvent evaluation agree to less than \(10^{-55}\) at all 16 parameter points. The values are high-precision numerical checks of the analytic result. Fig.~\ref{fig:linewidth} shows the sign crossing as the resolution changes.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{Fig2.pdf}
\caption{Zero-temperature ordinary-trace density response at \(t=0.1,d=0.2,\Delta =0.4\). (a) Numerical samples joined by lines centered on each projection's \(\Omega _{1}(g)\) at \(g=10^{-3}\). The response at the line center is negative for \(\eta =10^{-4}\) and positive for \(\eta =10^{-3}\). Solid and dashed curves denote 4D and 10D projections. (b) Samples at \(g=\pm 10^{-3}\) (circles/squares for positive/negative g) compared with the leading function \((-A_{1}/s+sB_{0})/\pi \). The vertical line marks \(s_{0}\). Every plotted matrix has a real spectrum. The companion archive includes all plotted samples.}\label{fig:linewidth}
\end{figure}

A finite readout window can also be checked directly from the lines at a fixed coupling. For a response with real simple poles as in Eq. (D.6), let \(c_\ell\) be the signed coefficient of each pole at \(a_\ell\) in the retarded response, including the negative-frequency partners. Separate the target pole \(a_1=\Omega_1\), with \(c_1=w_1<0\). For \(0<\eta\le r\), \(|\omega-\Omega_1|\le r\), and \(r<|\Omega_1-a_\ell|\) at each positive background coefficient, the Cauchy line formula gives
\[
 \frac{\pi S_\eta(\omega,g)}{\eta}
 \le \frac{w_1}{2r^2}
 + \sum_{c_\ell>0}\frac{c_\ell}{(|\Omega_1-a_\ell|-r)^2}.
\]
The target contribution is bounded above by \(w_1/(2r^2)\). Each positive background term is bounded using the nearest point in the frequency window. At \(g=0.001\) with the parameters of Table~\ref{tbl:t2}, the 80-digit line data give right-hand sides below \(-8\) for both the 4D and 10D examples at \(r=3\times10^{-4}\). Thus the negative readout in these numerical examples tolerates that much frequency error throughout \(0<\eta\le r\). Direct resolvent evaluations at both frequency edges and at the center cross-check the spectral evaluation. The inequality is exact for the stated line inputs, and the example uses numerical spectral data from the finite matrices.

\subsection{The finite-bath selection rule}\label{the-finite-bath-selection-rule}

The residue calculation identifies which low-state data matter. Let a finite real diagonal bath Hamiltonian have simple states a,b at energies \(0,\Delta >0\) and all other energies at least \(\Lambda >\Delta \). For \(H=H_B\otimes I+I\otimes (-t\sigma _x+d\sigma _z/2)+gV\otimes \sigma _z\) and \(D=I\otimes \sigma _z/2\), take real V with \(V_{ab}\) \(V_{ba}=-\nu <0\). For \(t\ne 0\) and \(2E\ne \Delta \),

\begin{equation}\label{eq:display-047}
w_1(g)=-\nu A_1g^2+O_P(g^3),\qquad
\Omega_1(g)=\Delta+(V_{aa}-V_{bb})\frac d{2E}g+O_P(g^2).
\end{equation}

Because D preserves the bath label, only the two low bath labels enter the first-order transition matrix element. Other states affect higher orders and the coupling window. If \(d\ne 0\), \(0<2E<\Delta \) and the (b,+) branch is also isolated from the higher joint spectrum---for example \(\Delta +2E<\Lambda \)---the second residue is \(-\nu A_{2}g^{2}+O_P(g^{3})\), with the ratio in \S 5.1. Its frequency shift is \((V_{aa}+V_{bb})d\) g/(2E); equal first-order shifts of the two lines use \(V_{bb}=0\) in \(M(2,5)\). The extra isolation condition is automatic there because \(\Lambda \ge 1\) and \(\Delta =0.4\). Rescaling \(V\to cV\) and \(g\to g/c\) leaves H unchanged and \(\nu g^{2}\) invariant, while the double-line ratio removes this common scale. This finite-bath rule explains the projection-independent leading coefficient; the positive-equilibrium spectral test used to interpret its sign is the standard one.

\section{Realization conditions and coupling controls}\label{source-dependence-and-realization}

Table~\ref{tbl:matched} tests a change in the coupling matrix at fixed carrier parameters. In the two-primary block the table's Hermitian coupling gives \(\operatorname{Tr} H_H^2-\operatorname{Tr}H^2=8g^2\), where \(H_H\) is the Hamiltonian using \(V_H\) of Sec.~5.2. This change in the coupling can therefore change the thermal trace. The zero enumeration in Sec. 3 concerns the complete uncoupled trace.

Pure \(M(2,5)\) does not select the added \(U(1)\). Its identity module has no level-one current, and assigning an ordinary additive nonzero \(U(1)\) charge \(q_{\phi }\) to \(\phi \) is incompatible with both nonzero \(\phi \times \phi \) channels: charge conservation would require \(2q_{\phi }=0\) and \(2q_{\phi }=q_{\phi }\). The carrier number and the boson winding in Appendix G are explicit conserved inputs. An operational realization specifies the state preparation, drive, evolution and measurement.

Appendix G describes a continuum candidate and its required inputs. Appendix F records the finite charge and transfer-matrix controls.

\section{Conclusions}\label{conclusions}

In the four-dimensional two-primary block, matching the entire thermal trace, the density operator \(D\) and the zero-temperature low-frequency coefficient still permits opposite weights at the same frequency. Matching the ground-state mean of \(D\) fixes the variance. At weak coupling in the low band, the primary-coupled coefficient exceeds the resulting upper bound for nonnegative weights at the same gaps.

Within each fixed admissible finite projection, the weakly coupled primary-field model has a positive low-frequency density coefficient and an isolated real-frequency pole with negative residue. This result uses the zero-temperature ordinary trace, nonzero hopping and a carrier splitting different from \(\Delta\). The leading residue is unchanged by the retained higher-energy states. For \(d\ne0\) and \(0<2E<\Delta\), with the second branch isolated, the ratio \(w_2(g)/w_1(g)\) tends as \(g\to0\) to a value fixed by \(t,d,\Delta\). The negative residue excludes a positive-inner-product Hermitian equilibrium realization of the same scalar response. The real-spectrum examples give a quantitative window for broadening and frequency error.

For the complete uncoupled \(M(2,5)\) trace, the congruence enumeration gives the sharp centered zero-free disk, finite counts, \(n(r)\sim 1/[5\log(1/r)]\), and \(J(r)=(1/5)\log[1/\log(1/r)]+C_F+o(1)\), with an explicit constant \(C_F\). These quantities benchmark computations with truncated characters. The module-selector example gives a separate finite-error calibration within a specified positive-response model.

\appendix
\renewcommand{\thetable}{\arabic{table}}
\setcounter{table}{4}
\section{Level-one primary-field projection}\label{appendixmark-a-level-one-primary-field-projection}

Use the conformal basis

\begin{equation}\label{eq:display-048}
(1,\phi,L_{-1}\bar L_{-1}\phi,L_{-1}\phi,\bar L_{-1}\phi),
\end{equation}

with each state normalized by the square root of its absolute Gram norm. The zero-mode angular average preserves spin; the vacuum has no level-one descendant. In this basis,

\begin{equation}\label{eq:display-049}
H_{Y,1}=\operatorname{diag}(2/5,0,2,1,1),\qquad
\eta_1=\operatorname{diag}(-1,1,1,-1,-1),
\end{equation} \begin{equation}\label{eq:display-050}
V_1=\begin{pmatrix}
0&-1&-2/5&0&0\\
1&C&C/10&0&0\\
2/5&C/10&4C/25&0&0\\
0&0&0&2C/5&0\\
0&0&0&0&2C/5
\end{pmatrix},\qquad C=C_{\phi\phi}^{\phi}.
\end{equation}

\(V_{1}^{\dagger}\eta _{1}=\eta _{1}V_{1}\) holds exactly. Tensoring these five states with the two \(Q=1\) positions in \S 5 gives the ten-dimensional Hamiltonian used for the second negative-response value.

\section{A common finite-error window}\label{appendixmark-b-a-common-finite-error-window}

\subsection{Analytic zero equation and derivative bounds}\label{analytic-zero-equation-and-derivative-bounds}

In the \(\beta \) lift, define

\begin{equation}\label{eq:display-051}
R(\beta)=e^{-2\beta/5}\left[\frac{H(e^{-\beta})}{G(e^{-\beta})}\right]^2,
\quad W(\beta,g)=\frac{Z_c(\beta,t+g)}{Z_c(\beta,t)},
\quad \Phi(\beta,g)=R(\beta)+W(\beta,g).
\end{equation}

R(\(\beta_*\)\()=-1\) and \(W(\beta ,0)=1\). The nonvanishing factors \(A_{\phi }\) and \(Z_c(\beta ,t)\) make \(\Phi =0\) equivalent to \(Z_{tot}=0\) on the domain below. Set \(a=\partial_\beta \Phi (\)\(\beta_*\)\(,0)=R'(\)\(\beta_*\)) and \(b=\partial_g\Phi (\)\(\beta_*\),0); \(k=-b/a\).

The program encloses the rectangle \(\lvert\operatorname{Re}(\beta-\beta_*)\rvert,\lvert\operatorname{Im}(\beta-\beta_*)\rvert\leq 0.003\) and \(\lvert\operatorname{Re}g\rvert,\lvert\operatorname{Im}g\rvert\leq 0.001\), which contains the required complex polydisk. Table~\ref{tbl:t3} lists the outward-rounded derivative bounds.

\begin{table}[htbp]
\centering
\caption{Strict enclosing derivative bounds for the full functions on the complex rectangle specified in Appendix B.}\label{tbl:t3}
\fontsize{8.5}{10.5}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.62\linewidth}>{\raggedleft\arraybackslash}p{.28\linewidth}@{}}
\toprule
Quantity & Strict enclosing bound \\
\midrule
Modulus of a & \textgreater1.04 \\
Modulus of b & \textless2.63 \\
sup modulus of \(\partial_\beta ^{2}\Phi \) & \textless2.10 \\
sup modulus of \(\partial_\beta \partial_g\Phi \) & \textless2.02 \\
sup modulus of \(\partial_g^{2}\Phi \) & \textless24.73 \\
\bottomrule
\end{tabular}
\end{table}

All derivatives are of the complete functions. For \(\delta =\beta -\)\(\beta_*\), Taylor's formula along \((s\delta ,sg)\), \(0\le s\le 1\), gives

\begin{equation}\label{eq:display-052}
|\Phi(\beta_*+\delta,g)-a\delta-bg|
\le\tfrac12 M_{\beta\beta}|\delta|^2
+M_{\beta g}|\delta g|+\tfrac12 M_{gg}|g|^2.
\end{equation}

On \(|\delta |=3|g|\), this remainder is less than \(27.875|g|^{2}\). Since

\begin{equation}\label{eq:display-053}
1.04\cdot3-2.63-27.875\cdot0.001=0.462125>0,
\end{equation}

Rouch\'{e}'s theorem gives one root counting multiplicity in \(|\delta |<3|g|\) for every complex \(0<|g|\le 0.001\). It is simple and joins the known simple root at \(g=0\) analytically. Evaluating the Taylor bound at that root gives

\begin{equation}\label{eq:display-054}
|\delta-kg|<\frac{27.875}{1.04}|g|^2<27|g|^2.
\end{equation}

\subsection{Complete products and exact arithmetic}\label{complete-products-and-exact-arithmetic}

The implementation uses integer endpoints divided by \(2^{192}\). Every arithmetic operation rounds outward with integer floor and ceiling; square-root endpoints use integer square roots. \(\pi \) is enclosed by Machin's alternating arctangent series. Exponentials use Taylor sums with a geometric bound on the omitted terms, evaluated at box centers with an analytic disk bound for input uncertainty. The carrier square root is enclosed by its binomial series about \(E^{2}=1/2\), with an explicit tail.

Let \(c_n=1\) for \(n\equiv 1,4\) mod5, \(c_n=-1\) for \(n\equiv 2,3\), and \(c_n=0\) otherwise. For \(\ell =\log \) R,

\begin{equation}\label{eq:display-055}
\ell'=-2/5+2\sum_{n\ge1}c_n\frac{nq^n}{1-q^n},\qquad
\ell''=-2\sum_{n\ge1}c_n\frac{n^2q^n}{(1-q^n)^2},\quad q=e^{-\beta}.
\end{equation}

Products and sums retain \(n\le 90\). The program verifies \textbar q\textbar\textless s=0.29 on the whole rectangle. Tails of \(\ell \), \(\ell '\) and \(\ell ''\) are respectively bounded by

\begin{equation}\label{eq:display-056}
T_0=\frac{2s^{N+1}}{(1-s)(1-s^{N+1})},\quad
T_1=\frac{2(N+1)s^{N+1}}{(1-s)^2(1-s^{N+1})},
\end{equation} \begin{equation}\label{eq:display-057}
T_2=\frac{2(N+1)^2(1+s)s^{N+1}}{(1-s)^3(1-s^{N+1})^2},\qquad N=90.
\end{equation}

The multiplicative product error uses \(\exp (T_{0})-1\). \(R'=R\ell '\) and \(R''=R[(\ell ')^{2}+\ell '']\) then include the full tails. \(Z_c\) and its derivatives are enclosed directly; every divisor is checked to exclude zero.

\subsection{Response remainder and combined prediction}\label{response-remainder-and-combined-prediction}

At \(\beta _{0}=2\) let \(E(s)=\sqrt{s^{2}+1/4}\), \(z(s)=2+2\cosh (2E(s))\) and \(n(s)=s^{2}\sinh (2E(s))/(2E(s)^{3})\). The response can be evaluated without subtracting thermal free energies:

\begin{equation}\label{eq:display-058}
C(g)=\frac{n(t+g)+R(2)n(t)}{z(t+g)+R(2)z(t)},\qquad t=1/2.
\end{equation}

Second-order interval Taylor jets enclose \(C''/2\) throughout the real interval \(|g|\le 0.001\) by 0.299646891368 in modulus, hence by 0.3. Taylor's integral remainder gives \(|C-C_{0}-c_{1}g|\le 0.3g^{2}\). The center enclosures also give \(|c_{1}|/|k|<0.055\), so projection onto k yields the combined constant \(0.3+0.055\times 27=1.785\). Orthogonal projection is contractive, giving the perpendicular bound in Appendix B.4.

The inequalities are interval certificates for this specified model. A different q-Pochhammer implementation numerically checks the center values and both signs of the coupling; those diagnostics are separate from the proof.

\subsection{Carrier response and calibration data}\label{module-selector-details}

With a bond phase \(a\), site potentials \(\varphi_i\), and units \(\hbar=1\) and unit carrier charge, the carrier Hamiltonian in module \(s\) is
\[
 h_s[a,\varphi_1,\varphi_2]=dD
 -t_s(e^{ia}c_1^\dagger c_2+e^{-ia}c_2^\dagger c_1)
 +\varphi_1n_1+\varphi_2n_2.
\]
The gauge-invariant source is \(\dot a+\varphi_1-\varphi_2\). With \(J=\partial_a H\), the continuity equations are \(\dot n_1=-J\), \(\dot n_2=J\). The convention \(\chi_{AB}(t)=-i\theta(t)\operatorname{Tr}\rho[A(t),B(0)]\) with Fourier factor \(e^{i\omega t}\) gives
\[
 K_{aa}^R(z)=\langle\partial_a^2H\rangle+\chi_{JJ}^R(z)=z^2\chi_{DD}^R(z).
\]
The contact term accounts for the vanishing static curvature under the open-bond phase transformation \(H(a)=e^{iaD}H(0)e^{-iaD}\).

For \(\beta>0\) and \(E_s>0\), a single module has
\[
 C_s^{\mathrm{AC}}=\frac{t_s^2\tanh(\beta E_s/2)}{4E_s^3},\qquad
 K_{aa,s}^R(z)=-C_s^{\mathrm{AC}}z^2+O(z^4).
\]
The coefficient is positive for \(t_s\ne0\) and vanishes for \(t_s=0\), \(d\ne0\). The combined expansion is valid for \(|z|<2\min_s E_s\) with nonzero gaps. The complete response is \(\sum_s w_s C_s^{\mathrm{AC}}\), where \(w_s=A_sZ_c(\beta,t_s)/Z_{\mathrm{tot}}\). These positive weights also give a classical mixture of the reduced carrier states. The isothermal coefficient includes the extra term \(\beta d^2\operatorname{sech}^2(\beta E_s/2)/(32E_s^2)\) for population readjustment. The calibration uses the retarded coefficient.

At the parameters of Sec.~4, \(C_0=0.1076321464475685\), \(c_1=0.1379862502601298\) and \(k=-1.3786933792167762+2.1135153427431663i\). Thus
\[
 \Delta C^{\mathrm{AC}}
 =-0.0298756943334461\operatorname{Re}\Delta\beta
   +0.0457989711858298\operatorname{Im}\Delta\beta+O(g^2).
\]
At \(g=0.001\), the independently evaluated coefficient is \(0.1077699467885764\) and the calibration estimate is \(0.1077699995247356\). The perpendicular displacement \(\delta\beta_\perp=\Delta\beta-k\widehat g\) has modulus at most \(27g^2\). An additional displacement error at most \(\varepsilon\) adds less than \(0.055\varepsilon\) to the coefficient error bound and at most \(\varepsilon\) to the perpendicular error bound. Uncertainty in \(t\), \(d\), \(\beta_0\) or response readout requires separate propagation. Access to the complex-temperature zero in an experiment requires spectral reconstruction or a specified interference protocol.

\section{Complete zero enumeration and potential asymptotics}\label{appendixmark-c-complete-zero-enumeration-and-potential-asymptotics}

\subsection{The two modular orbits}\label{the-two-modular-orbits}

For \(x\ne 0\) choose \(x=e^{2\pi i\tau /5}\), so lifts differ by \(\tau \to \tau +5m\). Set \(q=x^5\) and \(r(\tau)=\chi_1(\tau)/\chi_\phi(\tau)\). The products are nonzero in the disk and \(F(x)=G(q)^2[1+r(\tau)^2]\). Duke's Hauptmodul makes r a degree-one coordinate on \(X(5)\) \cite[Sec.6]{r4}. For \(\tau _s=(7s+i)/5\), \(s=\pm 1\), the complete preimage of \(r=si\) in the upper half-plane is \(\Gamma (5)\tau _s\).

Choose the SL representative \(\gamma =((a,b),(5v,d))\equiv I\) mod5 and set \(u=d+7sv\), \(N=u^{2}+v^{2}\). Its determinant gives gcd(u,v)=1 and \(u-2sv\equiv 1\) mod5, and

\begin{equation}\label{eq:display-059}
\operatorname{Im}\gamma\tau_s=\frac1{5N}.
\end{equation}

Conversely, any primitive pair with that congruence gives \(d=u-7sv\). For \(v\ne 0\) choose \(ad\equiv 1\) mod25\textbar v\textbar{} and \(b=(ad-1)/(5v)\); for \(v=0\) the only allowed primitive choice is \(u=d=1\). The possible top rows differ by five times the bottom row and hence give the same x.

There is no further quotient of these pairs. \(\Gamma (5)\) has no nontrivial upper-half-plane stabilizer: a representative congruent to I has trace 2 mod5, excluding the nontrivial elliptic integer traces \(-1,0,1\). Two equal x values differ by \(T^{5m}\), so a second pair would create such a stabilizer. The two s branches are disjoint since r is invariant under \(T^{5}\) and \(+i\ne -i\).

Put \(A=7sa+5b\). Then \(au-Av=1\), \(j=Au+av\) and

\begin{equation}\label{eq:display-060}
\gamma\tau_s=\frac{j+i}{5N},\qquad
j^2+1=N(A^2+a^2),\quad A\equiv7sa\pmod{25}.
\end{equation}

Thus every orbit point gives \(j^{2}\equiv -1\) mod25N and the stated \(x_{N,j}\). To prove surjectivity for all N, count both finite sets, rather than extrapolate an enumeration.

\subsection{Gaussian factorization and completeness}\label{gaussian-factorization-and-completeness}

Primitive ordered representations \(N=u^{2}+v^{2}\) exist precisely when \(N=2^{\varepsilon}\prod_{p\equiv1\pmod4}p^{e_p}\), \(\varepsilon\in\{0,1\}\). Unique factorization in Z{[}i{]} gives \(4\cdot 2^{\omega _{1}(N)}\) such representations: every split-prime power must lie wholly in one Gaussian conjugate factor, with four unit choices. An inert prime or a factor four would give a common divisor.

The map \(u+iv\to u-2sv\) mod5 is a ring map to \(F_{5}\). Multiplication by i cycles the four nonzero residues. When \(5\nmid N\) each unit orbit contributes one pair for each s. When 5\textbar N half the Gaussian prime allocations map to zero and half have one allowable unit choice. Across both s this gives \(2^{1+\omega _{1}(N)-1_{5|N}}\). The Chinese remainder theorem and the two Hensel lifts at every odd \(p\equiv 1\) mod4 give exactly the same count for \(j^{2}\equiv -1\) mod25N; mod2 has one root and mod4 none. The already injective map is therefore surjective for every N.

Duke's derivative identity \cite[Eq.(7.10)]{r4} gives

\begin{equation}\label{eq:display-061}
\frac5{2\pi i}\frac{r'}r=\frac{\eta(\tau)^5}{\eta(5\tau)}\ne0.
\end{equation}

At \(r=\pm i\), \(F_x=G^2\,2r r^{\prime}\,5/(2\pi i x)\ne0\). Simplicity thus follows directly from the classical modular structure.

\subsection{Counting the boundary shells}\label{counting-the-boundary-shells}

Let \(A(X)=\sum _{N\le X}\rho (25N)\). The pair parametrization shows that \(A(X)\) is the sum of the two primitive-lattice counts with \(u-2sv\equiv 1\) mod5 in \(u^{2}+v^{2}\le X\). M\"{o}bius inversion uses only divisors n coprime to 5. After \(u=nm,v=n\ell \), the remaining congruence is \(m-2s\ell \equiv n^{-1}\) mod5, a coset of an index-five lattice. A fundamental-cell boundary-strip argument gives \(\pi R^{2}/5+O(R+1)\) points in every such coset, uniformly over its five offsets. Therefore

\begin{equation}\label{eq:display-062}
A(X)=\frac{2\pi X}{5}\sum_{5\nmid n}\frac{\mu(n)}{n^2}
+O(\sqrt X\log(2X))
=\frac5{2\pi}X+O(\sqrt X\log(2X)),
\end{equation}

using \(\sum _{5\nmid n}\mu (n)/n^{2}=1/[\zeta (2)(1-5^{-2})]=25/(4\pi ^{2})\). Completing the sum beyond \(\sqrt{X}\) contributes only \(O(\sqrt{X})\). The open/closed boundary-shell difference is absorbed by the same error. Substitution of \(X=K_{0}/h\) proves the boundary count. As an arithmetic check, for Re \(z>1\),

\begin{equation}\label{eq:display-063}
\sum_{N\ge1}\frac{\rho(25N)}{N^z}
=\frac{2}{1+5^{-z}}\frac{\zeta(z)L(z,\chi_4)}{\zeta(2z)},
\end{equation}

whose residue at one is \(5/(2\pi )\). The lattice proof supplies the error without relying on that pole alone as a Tauberian argument.

\subsection{Jensen mean and computational enclosures}\label{jensen-mean-and-computational-enclosures}

Let \(c_N=\rho (25N)\), \(A(u)=\sum _{N\le u}c_N\), \(K_{0}=2\pi /25\) and \(a=5/(2\pi )\), and write \(E_A(u)=A(u)-au\). For \(h=\log (1/r)\) and \(Y=K_{0}/h\ge 1\), the shell of index Y has zero Jensen weight whenever Y is an integer. Thus partial summation, including the jump \(A(1)=2\) from \(A(1^{-})=0\), gives \begin{equation}\label{eq:display-064}
J(r)=K_0\sum_{N\le Y}\frac{c_N}{N}
       -\frac{K_0}{Y}A(Y)
     =\frac15\log Y+K_0\int_1^Y\frac{E_A(u)}{u^2}\,du .
\end{equation} The lattice estimate in C.3 makes \(I=\int _{1}^\infty E_A(u)u^{-2}du\) absolutely convergent. To evaluate it, use \begin{equation}\label{eq:display-065}
D(s)=s\int_1^\infty A(u)u^{-s-1}\,du
=\frac{as}{s-1}+s\int_1^\infty E_A(u)u^{-s-1}\,du ,
\qquad \Re s>1 .
\end{equation} If \(D(s)=a/(s-1)+b+O(s-1)\), dominated convergence at \(s=1\) gives \(I=b-a\). On the other hand, \begin{equation}\label{eq:display-066}
D(s)=\zeta(s)H(s),\qquad
H(s)=\frac{2L(s,\chi_4)}{(1+5^{-s})\zeta(2s)} ,
\end{equation} where H is analytic near one, \(H(1)=a\), and \begin{equation}\label{eq:display-067}
\frac{H'(1)}{H(1)}
 =\frac{\log5}{6}
 +\frac{L'(1,\chi_4)}{L(1,\chi_4)}
 -2\frac{\zeta'(2)}{\zeta(2)}.
\end{equation} Consequently \(b=a\gamma _E+H'(1)\), and the constant in \S 3.1 is \begin{equation}\label{eq:display-068}
\boxed{
C_F=\frac15\left[
\log\frac{2\pi}{25}+\gamma_E-1+\frac{\log5}{6}
+\frac{L'(1,\chi_4)}{L(1,\chi_4)}
-2\frac{\zeta'(2)}{\zeta(2)}
\right].
}
\end{equation} Independent high-precision evaluations using Dirichlet derivatives and a gamma-quotient/Euler--Maclaurin representation give the diagnostic value \begin{equation}\label{eq:display-069}
C_F=-0.0300023741037185114824683736938367543583\ldots .
\end{equation} The exact remainder is \begin{equation}\label{eq:display-070}
J(r)-\frac15\log(1/h)-C_F
=-K_0\int_Y^\infty \frac{E_A(u)}{u^2}\,du
=O\!\left(\sqrt h\log(1/h)\right).
\end{equation} The numerical value is a diagnostic evaluation of the explicit expression; the error estimate follows from the lattice proof.

The two index-five lattices admit orthogonal bases (2s,1), \((-s,2)\), \(s=\pm 1\), with covering radius \(\delta =\sqrt{5/2}\). Comparing their translated square cells with disks and applying the same M\"{o}bius inversion gives, uniformly for \(X\ge 1\), \begin{equation}\label{eq:display-071}
|E_A(X)|\le\sqrt X\,[B\log X+C],\qquad
B=\frac{2\pi\delta}{5},\quad
C=\frac{4\pi\delta}{5}+\frac{9\pi}{5}.
\end{equation} Therefore, for \(Y\ge 1\), \begin{equation}\label{eq:display-072}
\left|J(r)-\frac15\log(1/h)-C_F\right|
 \le\frac{K_0}{\sqrt Y}
 \left(2B\log Y+4B+2C\right).
\end{equation} This elementary bound supplies a uniform tail control; it is not a claim of sharp numerical accuracy at the displayed finite cutoffs.

The exact-arithmetic package independently compares orbit and congruence counts through \(N=250\), encloses root radii by rational Machin/Taylor bounds and establishes the listed finite counts. There are 200 roots with \(N\le 250\). Excluding \(x_*\) and its conjugate leaves 198 competitors; the conjugate distance is checked separately. Comparing those 198 roots and bounding every \(N\ge 251\) radially proves the stated nearest-neighbour result. Integer coefficient sums through \(X=10^{6}\) give \(A(X)=795740\), providing an independent numerical check of the proven asymptotic. Parabolic \(\Gamma (5)\) sequences send distinct roots toward \(x=1\), so no positive lower bound applies to every pairwise root distance.

\section{Weak-primary density poles}\label{appendixmark-d-weak-primary-density-poles}

\subsection{Isolated branches and the zero-temperature limit}\label{isolated-branches-and-the-zero-temperature-limit}

Order the two primary labels as \(1,\phi \), with \(\varepsilon _{1}=\Delta \) and \(\varepsilon _{\phi }=0\); all other retained \(\varepsilon \) are at least one. Let \(|s\rangle \) diagonalize \(h_c=-t\sigma _x+d\sigma _z/2\) with eigenvalues sE. At \(g=0\) the ground \((\phi ,-)\) is unique. The eigenvalue \(\Delta -E\) of \((1,-)\) can meet a state from the opposite carrier branch only when \(\varepsilon =\Delta -2E\). The retained spectrum permits this only at \(\varepsilon =0,2E=\Delta \). It cannot meet an equal-branch descendant. Thus the two branches needed for the first pole are simple and isolated for every \(E>0\) with \(2E\ne \Delta \), regardless of degeneracies among higher states.

For each fixed finite projection, resolvent contours around those eigenvalues remain invertible at sufficiently small \(|g|\). Analytic perturbation gives two simple branches. For real \(g\) the total compressed Hamiltonian \(H_P\) is self-adjoint with respect to \(\Gamma_P=\eta_P\otimes I_2\), so its spectrum is invariant under complex conjugation. Each isolated simple branch is unique inside a conjugation-invariant contour and hence remains real for sufficiently small real \(g\). The ground retains strictly smallest real part. Consequently \(e^{-\beta H_P}/\operatorname{Tr}e^{-\beta H_P}\) tends to its rank-one spectral projector as \(\beta\to\infty\). Possible high-energy Jordan polynomials or complex conjugate pairs are exponentially suppressed in that limit. This establishes the ordinary-trace limit and its local resolvent; operational stability requires a separate dynamical analysis.

\subsection{The first residue}\label{the-first-residue}

For isolated unperturbed joint branches i,j, let \(K=V\otimes \sigma _z\). Normalized left/right eigenvector perturbation gives

\begin{equation}\label{eq:display-073}
B_{ij}^{(1)}=\sum_{k\ne i}\frac{K_{ik}D_{kj}}{E_i-E_k}
+\sum_{k\ne j}\frac{D_{ik}K_{kj}}{E_j-E_k}.
\end{equation}

Only the chosen i,j must be simple; this does not define a nondegenerate diagonalization of the higher subspaces. Since \(D\) preserves the conformal label and \(K=2(V\otimes I_2)D\), all nonzero intermediate terms have a lowest-primary label. The resulting cross-primary first-order element contains only carrier intermediate states:

\begin{equation}\label{eq:display-074}
B_{a,s;b,r}=2gV_{ab}\sum_{p=\pm}D_{sp}D_{pr}
\left[\frac1{\epsilon_b-\epsilon_a+(r-p)E}
-\frac1{\epsilon_b-\epsilon_a+(p-s)E}\right]+O_P(g^2).
\end{equation}

For \(r=s\), \(D_{s,-s}^{2}=t^{2}/(4E^{2})\), so

\begin{equation}\label{eq:display-075}
B_{a,s;b,s}=-\frac{2s gV_{ab}t^2}{E(\Delta^2-4E^2)}+O_P(g^2).
\end{equation}

The vacuum/\(\phi \) entries have \(V_{1\phi }V_{\phi 1}=-1\). Their product gives \(-A_{1}g^{2}+O_P(g^{3})\), independently of the diagonal constant C and all descendants. The first-order energy shifts are \(gV_{aa}\) s d/(2E), which give \(\Omega _{1}=\Delta +Cd\) \(g/(2E)+O_P(g^{2})\).

The sign is exact at sufficiently small nonzero g, rather than an inference from a truncated series alone. The projected matrices satisfy \(H_P^\dagger\Gamma_P=\Gamma_PH_P\) and \(D^\dagger\Gamma_P=\Gamma_PD\). For a simple real branch with right eigenvector \(r_i\) and \(n_i=r_i^\dagger\Gamma_Pr_i\), the associated left vector is \(r_i^\dagger\Gamma_P/n_i\) and

\begin{equation}\label{eq:display-076}
B_{ij}B_{ji}=\frac{|r_i^\dagger\Gamma_P D r_j|^2}{n_i n_j}.
\end{equation}

The ground branch has positive \(n_i\) and the vacuum branch negative \(n_j\), continuously inherited from their primary states. The explicitly nonzero first-order coefficient makes the numerator nonzero for all sufficiently small real \(g\ne 0\). This yields a strictly negative residue.

\subsection{The second line and positive low-frequency limit}\label{the-second-line-and-positive-low-frequency-limit}

Under \(0<2E<\Delta \), the other two low branches are isolated from the remaining \(\varepsilon \ge 1\) spectrum as well. The cross-carrier first-order formula above gives the \(ground\to (1,+)\) coefficient \(A_{2}\) stated in \S 5.1; it vanishes at this order for \(d=0\). Both frequencies receive the same Cd g/(2E) shift, giving \(\Omega _{2}-\Omega _{1}=2E+O_P(g^{2})\) and the stated ratio.

In the zero-temperature ordinary-trace limit, let \(P_{0}=|r_{0}\rangle \langle l_{0}|\), with \(\langle l_{0}|r_{0}\rangle =1\), and set \(Q_\perp =I-P_{0}\) and \(L=(H-E_0)|_{\operatorname{Ran}Q_\perp}\). The exact finite-matrix response is

\begin{equation}\label{eq:display-077}
\chi_{DD}(z)=\langle l_0|D Q_\perp
\big[(z-L)^{-1}-(z+L)^{-1}\big]Q_\perp D|r_0\rangle.
\end{equation}

The inverses act on Ran \(Q_\perp \), and the projectors need not be orthogonal. The Fourier--Laplace formula first holds in a sufficiently high half-plane and then defines this rational function by meromorphic continuation. This permits defective and complex high-energy sectors. A diagonalizable L gives the simple-pole sum

\begin{equation}\label{eq:display-078}
\chi_{DD}(z)=\sum_{j\ne0}w_{0j}
\left[\frac1{z-\Omega_j}-\frac1{z+\Omega_j}\right].
\end{equation}

Visible Jordan blocks can instead generate higher-order poles. Around the isolated real transition \(\Omega _{1}(g)\), the exact response has the local decomposition \(\chi _{DD}(z,g)=w_{1}(g)/(z-\Omega _{1}(g))+R_P(z,g)\), with \(R_P\) jointly analytic in z,g on a fixed neighborhood of \(\Delta \) for sufficiently small \textbar g\textbar. The remainder contains the negative-frequency partner and every other transition, so none cancels the isolated negative residue. Excited-to-excited terms vanish in the ground-projector limit.

At \(g=0\) only the carrier flip is visible:

\begin{equation}\label{eq:display-079}
R_P(z,0)=\frac{t^2}{4E^2}\left[\frac1{z-2E}-\frac1{z+2E}\right],
\qquad -\chi_{DD}(0,0)=\frac{t^2}{4E^3}>0.
\end{equation}

Continuity of the reduced resolvent at zero preserves the positive low-frequency coefficient. Neither this argument nor the local pole statement requires the high-energy sectors to be diagonalizable.

\subsection{Temperature, realizations and controls}\label{temperature-realizations-and-controls}

For a diagonalizable Hamiltonian with real spectrum at finite \(\beta\), a pole weight is the sum over all transitions at that frequency, each weighted by \(p_i-p_j\). An isolated negative transition remains negative when no other transition shares its pole. Exact coincidences require their summed weight; the zero-temperature theorem avoids cancellation by suppressing all excited initial states.

The equilibrium spectral-positivity criterion of Sec.~\ref{weak-coupling-negative-poles-despite-a-positive-low-frequency-coefficient} applies to this comparison. A normalized \(H/H^{\dagger}\) no-jump response \cite{r8}, a metric-defined physical observable \cite{r9} or another source prescription \cite{r11} is a changed problem.

The retained checks use exact SymPy identities for the first-order transformation, 80-digit spectra at both signs of g and Hermitian controls in which the actual off-diagonal matrix is changed to a Hermitian one. Merely relabelling a Gram sign would not change the ordinary-trace result. Additional finite stress matrices contain degenerate or complex high states while retaining the isolated low-frequency pole with negative residue.

\subsection{Local resolution and detuning estimates}\label{local-resolution-and-detuning-estimates}

Choose a fixed neighborhood of \(\Delta\) excluding every other unperturbed ground-state transition. Analytic spectral projection around the simple target branch leaves a jointly analytic \(R_P\) there. For real \(g\) the ground-state spectral projector is \(\Gamma_P\)-self-adjoint. Together with \(D^\dagger\Gamma_P=\Gamma_P D\), this gives \(\chi_{DD}(\bar z,g)=\overline{\chi_{DD}(z,g)}\). Subtracting the real target pole and residue preserves this reflection identity; consequently \(R_P\) is real on real \(z,g\). On a compact subdomain its required derivatives are bounded, with constants depending on \(P,t,d\) and the chosen domain. Differentiating the carrier expression in D.3 gives \(-\partial_zR_P(\Delta,0)=B_0\). Therefore

\begin{equation}\label{eq:display-080}
-\operatorname{Im}R_P(\Omega_1(g)+i\eta,g)
=\eta B_0+O_P(|g|\eta+\eta^3).
\end{equation}

The isolated pole contributes \(w_{1}/\eta \) at its tracked center. Combining this with \(w_{1}=-A_{1}g^{2}+O_P(g^{3})\) proves \S 5.2, with remainder and first s-derivative uniform for s in each compact subset of \((0,\infty )\).

For each sign \(\sigma =\pm 1\), write \(g=\sigma \rho \), \(\rho \ge 0\). The scaled function \(\pi S_{s\rho }(\Omega _{1}(\sigma \rho ),\sigma \rho )/\rho \) extends real analytically to \(\rho =0\): \(w_{1}(\sigma \rho )/\rho ^{2}\) is analytic and the imaginary part of the real-analytic background has an odd-power expansion in \(\eta =s\rho \). At \(\rho =0\) its zero is \(s_{0}=\sqrt{A_{1}/B_{0}}\) and its s-derivative there is \(2B_{0}>0\). The implicit-function theorem gives \(s_\sigma (\rho )=s_{0}+O_P(\rho )\), locally unique, with the same positive derivative. Multiplying by \(\rho \) gives the stated \(\eta _{crit}\) and its negative-to-positive crossing.

With \(\delta =\kappa \rho +O(\rho ^{2})\), the exact pole contribution is \(w_{1}\eta /(\delta ^{2}+\eta ^{2})\), while the regular background remains \(\eta [B_{0}+O_P(\rho )]\). This gives the detuning formula. For \(|\kappa |<s_{0}\), its positive crossing is \(\sqrt{s_{0}^{2}-\kappa ^{2}}\), with derivative \(2B_{0}(1-\kappa ^{2}/s_{0}^{2})>0\). Apply the implicit-function theorem with \(\rho \) and \(\delta /\rho \) as independent real parameters near \((0,\kappa )\), then substitute \(\delta /\rho =\kappa +O(\rho )\). This gives the stated locally unique crossing and \(O_P(g^{2})\) remainder without assuming that the tracking error itself is analytic in g. No uniform assertion as \(s\to 0\), at the boundary \(|\kappa |=s_{0}\), or as \(P\to I\) is used.

\subsection{Finite-bath normalization and isolation}\label{finite-bath-normalization-and-isolation}

For the finite bath in \S 5.3, D preserves the bath label and \(K=2(V\otimes I_2)D\). In each perturbative sum of D.2 the intermediate bath label must therefore be a or b. The product of opposite matrix elements has the common factor \(V_{ab}\) \(V_{ba}=-\nu \); the remaining carrier factor is \(A_{1}\). This proves \(w_{1}=-\nu A_{1}g^{2}+O_P(g^{3})\). The diagonal energy derivatives are \(V_{aa}\) s d/(2E), giving the stated first-line shift. Under the additional second-branch isolation condition, the same calculation gives \(A_{2}\) and the second shift. In \(M(2,5)\), \(V_{aa}=C\) and \(V_{bb}=0\) when \(a=\phi ,b=1\), so both shifts coincide at first order. The general lemma does not assume that equality. Added high bath states need no nondegenerate perturbative eigenbasis.

\section{Finite zero certificates}\label{appendixmark-e-finite-zero-certificates}

\subsection{A zero-free region and a finite zero-count bound}\label{a-zero-free-region-and-a-finite-zero-count-bound}

The rational product bound yields \(F(0.7)<1.9712<2\). Since F has nonnegative coefficients and constant term one,

\begin{equation}\label{eq:display-081}
|F(x)-1|\le F(0.7)-1<1\quad (|x|\le0.7).
\end{equation}

Hence the closed disk \(|x|\le 0.7\) is zero-free. Independently \(F(0.9)<12\) and \((0.9/0.78)^{18}>12\) imply \(n(0.78)\le 17\). For real \(-1<x<1\) the function is a positive sum of real squares, with \(G(x^{5})\) nonzero. There are no real roots; nonreal roots occur in conjugate pairs. The bound therefore improves to 16, counting multiplicity. This independent Jensen estimate gives \(n(0.78)\le16\); the complete divisor in Section 3 gives the exact value \(n(0.78)=2\).

\subsection{An exact simple conjugate pair}\label{an-exact-simple-conjugate-pair}

The exact location follows from a classical special value. With \(q=e^{2\pi i\tau }\) and the fixed \(\tau \) lift, the Rogers--Ramanujan continued fraction is

\begin{equation}\label{eq:display-082}
r(\tau)=q^{1/5}\frac{H(q)}{G(q)}
=\frac{\chi_1(\tau)}{\chi_\phi(\tau)},\qquad
F(x)=G(q)^2[1+r(\tau)^2],\quad x=e^{2\pi i\tau/5}.
\end{equation}

Duke \cite[Eq. (2.7)]{r4} explicitly gives \(r((-7+i)/5)=-i\). The real product coefficients imply \(r(-\operatorname{conj} (\tau ))=\operatorname{conj} (r(\tau ))\), hence \(r((7+i)/5)=i\) and \(F(\exp [(-2+14i)\pi /25])=0\). We apply this known special value to the complete thermal trace. Duke also makes r a Hauptmodul for \(\Gamma (5)\) and gives a nonvanishing eta-quotient for \(r'/r\) \cite[Secs.6--7]{r4}. These classical facts imply simplicity of all interior roots. The following modular derivation is a self-contained character check. The finite-tail and contour estimates provide independent reproducible enclosures of these simple zeros.

In character order \((\chi _{1},\chi _{\phi })\), write

\begin{equation}\label{eq:display-083}
S=\begin{pmatrix}-a&b\\b&a\end{pmatrix},\qquad
a=\sqrt{\frac{5+\sqrt5}{10}},\quad
b=\sqrt{\frac{5-\sqrt5}{10}},
\end{equation} \begin{equation}\label{eq:display-084}
T=\operatorname{diag}(e^{11\pi i/30},e^{-\pi i/30}).
\end{equation}

These are character modular transformations \cite{r3}, not an assertion of physical Hilbert-space unitarity. At \(\tau =i\) the character vector is proportional to (1,u), \(u=(1+a)/b\), the +1 eigenvector of S. The modular element \(\gamma =TST^{-2}S^{-1}\) has integer matrix ((3,1),(2,1)) and maps i to (7+i)/5. Removing a common phase and setting \(\zeta =e^{2\pi i/5}\), its action gives

\begin{equation}\label{eq:display-085}
y_1=\zeta(-a\zeta^{-2}+1+a),\qquad
y_2=b\zeta^{-2}+au,\qquad y_2=-iy_1.
\end{equation}

The last equality is an exact radical identity. Thus \(\chi _{\phi }((7+i)/5)=-i\chi _{1}((7+i)/5)\), and

\begin{equation}\label{eq:display-086}
\boxed{x_*=\exp[(-2+14i)\pi/25],\qquad F(x_*)=0.}
\end{equation}

The corresponding lifted inverse temperature is \(\beta_*\)\(=2\pi /5-14\pi i/5\). To certify simplicity rather than merely cancellation, use \(N=50\), \(z_{0}=-145739130/10^{9}+i\cdot 763991275/10^{9}\), and \(\rho =10^{-5}\). The small disk lies inside \textbar x\textbar\textless r=0.78. Use \(R=0.9\) for the character tail and \(L(x)=F_N'(z_{0})(x-z_{0})\) as the comparison function. Table~\ref{tbl:t4} lists the exact rational estimates on \(|x-z_{0}|=\rho \).

\begin{table}[htbp]
\centering
\caption{Certified full-character contour estimates for the simple root in Appendix E.}\label{tbl:t4}
\fontsize{8.5}{10.5}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.58\linewidth}>{\raggedleft\arraybackslash}p{.28\linewidth}@{}}
\toprule
Bound & Certified value \\
\midrule
\(F_N\) residual & \(<1.7\times 10^{-9}\) \\
linear contour modulus & \(>4.1\times 10^{-5}\) \\
\(\rho ^{2}F_N''(0.78)/2\) & \(<1.13\times 10^{-8}\) \\
full-character tail & \(<2\times 10^{-12}\) \\
\bottomrule
\end{tabular}
\end{table}

The sum of the residual, quadratic term and infinite tail is smaller than the linear term. Rouch\'{e}'s theorem then gives exactly one root, counting multiplicity, in the disk. A separate rational enclosure places the exact \(x_*\) within \(4.452\times 10^{-10}\) of \(z_{0}\). Therefore \(x_*\) and its conjugate are simple roots of the full function. These finite contours do not by themselves establish global nearest-root status. The complete classification in \S 3 establishes that status and a sharp centered zero-free disk.

\section{Charge and transfer-matrix controls}\label{appendixmark-f-charge-and-transfer-matrix-controls}

For a finite Hermitian \(H_{0}\) with a commuting Hermitian Q, define

\begin{equation}\label{eq:display-087}
Z(\beta,\mu)=\operatorname{Tr}e^{-\beta(H_0-\mu Q)}
=\sum_q W_q(\beta)e^{\beta\mu q},\qquad
W_q(\beta)=\operatorname{Tr}_{\mathcal H_q}e^{-\beta H_0}.
\end{equation}

An imaginary chemical potential changes the relative phases of these sectors. Simultaneous diagonalization of \(H_{0}\) and Q excludes defective eigenvalue exceptional points of \(H_{0}-i\mu _{i}Q\). It does not exclude cancellation in the sum defining Z. The transfer matrix used to evaluate Z can have different spectral singularities from the many-body Hamiltonian.

Two exact checks fix the scope. First, \(q\in\{-1,0,1\}\) with \(H_{0}=(\log 4)q^{2}\) and \(\beta =1\) has charge conjugation \(q\leftrightarrow -q\), positive weights and conserved Q, but

\begin{equation}\label{eq:display-088}
Z(z)=1+\frac{z+z^{-1}}4,\qquad z=e^\mu,
\qquad zZ(z)=\frac{z^2+4z+1}{4}.
\end{equation}

Its zeros \(-2\pm \sqrt{3}\) are reciprocal and off the unit circle. Those symmetry and conservation conditions are therefore insufficient for a circle theorem. Second, the periodic ferromagnetic Ising chain has a diagonal \(H_{0}\) and conserved magnetization, whereas its transfer eigenvalues

\begin{equation}\label{eq:display-089}
\lambda_\pm=e^K\cosh\eta
\pm\sqrt{e^{2K}\sinh^2\eta+e^{-2K}}
\end{equation}

coalesce at \(\eta =i\theta _{e}\) with \(\sin \theta _{e}=e^{-2K}\). This gives a complex-field thermodynamic edge without a defective \(H_{0}-i\mu _{i}Q\). This one-dimensional square-root edge and the two-dimensional \(M(2,5)\) edge have different critical behavior.

A microscopic identification with \(M(2,5)\) requires its own dimension, locality, measure, accessible edge and soft-mode analysis. A local \(i\phi ^{3}\) expansion and power counting at a proposed fixed point do not, by themselves, establish that an arbitrary charge model reaches that fixed point. Here \(M(2,5)\) is a specified nonunitary model on which the analytic construction can be completed.

\section{A local continuum candidate}\label{appendixmark-g-a-local-continuum-candidate}

For an explicitly local candidate, add a compact boson \(\theta \equiv \theta +2\pi \) with stiffness \(g_B>0\) and velocity \(v>0\):

\begin{equation}\label{eq:display-090}
S_B=\frac{g_B}{4\pi}\int d\tau dx\,[v^{-1}(\partial_\tau\theta)^2+v(\partial_x\theta)^2],
\end{equation} \begin{equation}\label{eq:display-091}
j_\tau=\frac{\partial_x\theta}{2\pi},\quad
j_x=-\frac{\partial_\tau\theta}{2\pi},\quad
Q=\frac1{2\pi}\int dx\,\partial_x\theta\in\mathbb Z.
\end{equation}

With the stated Euclidean source \(i\int A_\mu j_\mu\), its nonzero-mode polarization is

\begin{equation}\label{eq:display-092}
\Pi_{\mu\nu}(\omega,p)
=\frac{t_\mu t_\nu}{2\pi g_B(\omega^2/v+vp^2)},\quad t=(p,-\omega),
\qquad q_\mu\Pi_{\mu\nu}=0.
\end{equation}

The boson supplies the \(U(1)\) label and normalization. In the uncoupled product, the \(M(2,5)\) factor cancels from normalized pure-current response. For the interaction analysis set \(v=1\), \(z=\tau +ix\), \(\partial =(\partial_\tau -i\partial_x)/2\) and \(\bar\partial=(\partial_\tau +i\partial_x)/2\), and define

\begin{equation}\label{eq:display-093}
J=i\partial\theta,\quad \bar J=i\bar\partial\theta,\qquad
S_\lambda=\lambda\int d^2x\,\phi J\bar J,\quad
J\bar J=-\tfrac14(\nabla\theta)^2.
\end{equation}

The neutral interaction \(\phi J\) \(\bar J\) has dimension 8/5, hence coupling dimension 2/5. In a specified translationally invariant reference state with \(m=\langle \phi \rangle \), its first-order effect is the stiffness shift \(g_B\to g_B-\pi \lambda m\). This single-stiffness shift uses the stated \(v=1\) convention; the earlier free polarization formula allows arbitrary \(v>0\). With the same currents at general v, writing \(\varepsilon =\pi \lambda m\) gives \(\delta g_B=-\varepsilon (v+v^{-1})/2\) and \(\delta v=\varepsilon (v^{2}-1)/(2g_B)\) to first order. The identity vacuum has \(m=0\); the lowest cylinder \(\phi \) state is a different reference state.

At second order, the \(\phi \times \phi =1+\phi \) fusion channels and JJ contractions generate local terms proportional to \(|x|^{-16/5}1\) and \(|x|^{-18/5}\phi \). Their short-distance integrals require vacuum-energy and pure-\(\phi \) counterterms. A quantitative continuum response at nonzero \(\lambda\) requires these counterterms, critical tuning, a choice of normalization, and convergence as the cutoff is removed.

\section*{Computational access}\label{computational-access}

Online Resource 1 describes the computational companion archived in \href{https://doi.org/10.5281/zenodo.24221963}{Zenodo version v2}. The archived \texttt{ESM\_1.zip} contains the original programs and saved outputs for the complete-character certificates, common-window interval proof, complete zero enumeration, primary projections, weak-source controls, explicit Jensen constant and finite-resolution figure. Its README maps each result to a program, parameter set and output; \texttt{SHA256SUMS.json} binds every archive member except itself. The portable runner resolves input and output paths without changing scientific formulas. Both figures are also supplied as standalone PDFs.

The common-window program uses exact outward-rounded interval arithmetic. The high-precision spectra and Jensen decimal evaluations are numerical diagnostics; the general asymptotic and small-coupling claims follow from the analytic proofs. The archive includes the parameters and all plotted samples, so the figure can be regenerated.

The accompanying computation contains line-based bounds and direct-resolvent checks for the finite frequency-error example. In \texttt{New\_result\_reproduction.zip}, \texttt{check\_spectral\_moments.py} reproduces the matched comparator and moment-bound examples. The reference output is \texttt{recorded/spectral\_moment\_checks.json}.

\section*{Statements and Declarations}\label{statements-and-declarations}

\subsection*{Funding}\label{funding}

No funding was received for this work.

\subsection*{Competing interests}\label{competing-interests}

The author declares no competing interests.

\subsection*{Data and code availability}\label{data-and-code-availability}

The source code, numerical results, exact-arithmetic certificates and plotting inputs for the previously archived calculations are in Zenodo version v2 (\url{https://doi.org/10.5281/zenodo.24221963}; file \texttt{ESM\_1.zip}). Online Resource 1 provides the archive description and access link. The readout-window and isospectral-comparison scripts and their generated data accompany the present manuscript. The work is theoretical and computational; no experimental or observational dataset was collected.

\subsection*{Ethics approval and consent}\label{ethics-approval-and-consent}

Not applicable. This study does not involve human participants or animals.

\subsection*{Author contribution}\label{author-contribution}

Rongzhen Dai formulated the research questions and directed the study. The author is responsible for the interpretation and final manuscript. The use of generative AI for research, computation and writing is described below.

\subsection*{Use of generative artificial intelligence}\label{use-of-generative-artificial-intelligence}

The author used OpenAI tools, including Codex, to develop the research questions and comparisons, locate and compare literature, assist with derivations, generate computational code, perform symbolic and numerical checks, and draft and revise text. The analytic arguments are given in the paper and appendices. The accompanying scripts and outputs document the numerical checks, including the real-spectrum line weights and finite-resolution bounds. The author evaluated the AI outputs, made the final scholarly judgments, and takes responsibility for the arguments, results, and submitted text.

\end{document}